\pdfoutput=1
\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1.2in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={On a conjecture of Qi on the completely monotonic degree of a function involving the tri- and tetragamma functions},pdfauthor={Aymen Mouaden}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\dcm}{\deg_{\mathrm{cm}}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Li}{\operatorname{Li}}

\begin{document}

\title[On a conjecture of Qi on completely monotonic degrees]{On a conjecture of Qi on the completely monotonic degree of a function involving the tri- and tetragamma functions}

\author{Aymen Mouaden}
\address{\'Ecole Polytechnique F\'ed\'erale de Lausanne (EPFL), 1015 Lausanne, Switzerland}
\email{aymen.mouaden@epfl.ch}

\subjclass[2020]{Primary 33B15; Secondary 26A48, 44A10}
\keywords{Completely monotonic function, completely monotonic degree, trigamma function, tetragamma function, Laplace transform, Bernstein's theorem}
\date{December 16, 2026}

\begin{abstract}
Let $\psi$ be the digamma function, let $\Psi(x)=[\psi'(x)]^2+\psi''(x)$ and, for $\lambda\in\R$, let
$h_\lambda(x)=\Psi(x)-\frac{x^2+\lambda x+12}{12x^4(x+1)^2}$.
F.~Qi proved that $h_\lambda$ is completely monotonic on $(0,\infty)$ if and only if $\lambda\le 0$, that $-h_\mu$ is completely monotonic if and only if $\mu\ge 4$, and conjectured that the completely monotonic degree of each of these functions is equal to~$4$.
This conjecture was refuted in 2026 by D.~S.~P.~Salazar and Pudim~AI.
We determine what holds instead: the degree of $-h_\mu$ is equal to $3$ for every $\mu\ge 4$, the degree of $h_0$ is equal to $2$, and the degree of $h_\lambda$ is a continuous and strictly decreasing function of $\lambda\le0$ which maps $(-\infty,0]$ onto $[2,3)$; in particular, it is not an integer for $\lambda<0$.
As a consequence, we describe all pairs $(r,\lambda)$ for which $x^rh_\lambda(x)$ or $-x^rh_\lambda(x)$ is completely monotonic.
The proofs rest on an explicit formula for the density in the Bernstein representation of $h_\lambda$, on two elementary positivity criteria for functions of the form $v(t)/(1-e^{-t})$, and on three inequalities for exponential polynomials, which are established by showing that all their Maclaurin coefficients are nonnegative.
\end{abstract}

\maketitle

\section{Introduction}

A function $f\colon(0,\infty)\to\R$ is called \emph{completely monotonic} if it is infinitely differentiable and
\[
(-1)^nf^{(n)}(x)\ge 0\qquad\text{for all } x>0 \text{ and } n=0,1,2,\dots.
\]
By the Bernstein--Widder theorem \cite[p.~161, Theorem~12b]{Widder}, \cite[Theorem~1.4]{SSV}, this is the case if and only if
\begin{equation}\label{eq:bernstein}
f(x)=\int_{[0,\infty)}e^{-xt}\,\dd\mu(t),\qquad x>0,
\end{equation}
for a nonnegative measure $\mu$ on $[0,\infty)$ such that the integral converges for every $x>0$; the measure $\mu$ is then unique.

In order to measure how strongly a function is completely monotonic, Guo and Qi~\cite{GuoQi} introduced the following notion, which is closely related to the completely monotonic functions of positive order of Koumandos and Pedersen~\cite{KP}.

\begin{definition}\label{def:degree}
Let $f$ be completely monotonic on $(0,\infty)$ and put $f(\infty):=\lim_{x\to\infty}f(x)$. The \emph{completely monotonic degree} of $f$ is
\[
\dcm^x[f(x)]:=\sup\bigl\{r\ge 0:\ x^{r}\,[f(x)-f(\infty)]\ \text{is completely monotonic on } (0,\infty)\bigr\}\in[0,\infty].
\]
\end{definition}

By Lemma~\ref{lem:degree} below, the set appearing in Definition~\ref{def:degree} is a closed interval containing~$0$. Hence, if $r_0:=\dcm^x[f(x)]$ is finite, then for $r\ge0$ the function $x^{r}[f(x)-f(\infty)]$ is completely monotonic if and only if $r\le r_0$, and Definition~\ref{def:degree} agrees with \cite[Definition~1.1]{Qi20}.

Let $\Gamma$ be Euler's gamma function and $\psi=\Gamma'/\Gamma$ the digamma function; the derivatives $\psi'$ and $\psi''$ are called the trigamma and tetragamma functions. The function
\[
\Psi(x):=[\psi'(x)]^2+\psi''(x),\qquad x>0,
\]
is positive, and even completely monotonic, on $(0,\infty)$; it occurs in many inequalities and monotonicity results for the gamma and polygamma functions, see the survey \cite{QA} and the references given there. According to \cite[Section~3.12]{QA}, results of Koumandos~\cite{Koumandos} imply that $x^2\Psi(x)$ and $x^3\Psi(x)$ are completely monotonic, and Qi~\cite[Theorem~4.1]{Qi20} proved that
\begin{equation}\label{eq:degPsi}
\dcm^x[\Psi(x)]=4 .
\end{equation}
For a real parameter $\lambda$ consider now
\begin{equation}\label{eq:h}
h_\lambda(x):=\Psi(x)-\frac{x^2+\lambda x+12}{12\,x^4(x+1)^2},\qquad x>0 .
\end{equation}

\begin{theoremA}[Qi {\cite[Theorem~1]{Qi15}}]
The function $h_\lambda$ is completely monotonic on $(0,\infty)$ if and only if $\lambda\le 0$, and $-h_\lambda$ is completely monotonic on $(0,\infty)$ if and only if $\lambda\ge 4$.
\end{theoremA}

(In \cite{Qi15} the function $h_\lambda$ is denoted by $f_\lambda$; we follow the notation of \cite{Qi20}.) Further completely monotonic functions of the form $\Psi-R$ or $R-\Psi$ with a rational function $R$, and the resulting bounds for $\Psi$, were obtained in \cite{AAM,ATM}. In view of \eqref{eq:degPsi}, Qi proposed the following conjecture. It is stated as the second open problem in \cite[Remark~7.4]{Qi20}, and it already appears as formula~(4.8) in the preprint version \texttt{arXiv:1301.0154v3} of \cite{Qi20}.

\begin{conjecture}[Qi]
The completely monotonic degrees of $h_\lambda$ and $-h_\mu$ with respect to $x\in(0,\infty)$ satisfy
\[
\dcm^x[h_\lambda(x)]=\dcm^x[-h_\mu(x)]=4
\]
if and only if $\lambda\le 0$ and $\mu\ge 4$.
\end{conjecture}

In other words, the degree is predicted to be equal to $4$ for every admissible value of the parameter. The problem of finding these degrees is also raised in the survey \cite[Section~3.4]{QA}.

The conjecture is false. To the best of our knowledge, this was first shown by Salazar and Pudim~AI~\cite{Pudim}: the counterexamples APP-0020 and APP-0041 of~\cite{Pudim}, which are dated 31~May 2026 and 3~June 2026 in the public applications changelog of that project, establish the expansion \eqref{eq:laurent} below and deduce from it that the functions $x^4h_\lambda(x)$ with $\lambda\le0$ and $-x^4h_\mu(x)$ with $\mu\ge4$ are increasing near the origin. Hence these functions are not completely monotonic, which disproves the conjecture.

The purpose of this note is to determine the completely monotonic degrees of $h_\lambda$ and $-h_\mu$. We first record the expansion at the origin, together with the upper bounds for the degrees which it implies.

\begin{proposition}\label{prop:laurent}
Let $c_0:=\frac{\pi^2}{3}-\frac{37}{12}=0.2065\ldots$. For every $\lambda\in\R$,
\begin{equation}\label{eq:laurent}
h_\lambda(x)=-\frac{\lambda}{12}\,\frac1{x^{3}}+\Bigl(c_0+\frac{\lambda}{6}\Bigr)\frac1{x^{2}}+O\Bigl(\frac1x\Bigr)\qquad\text{as } x\to 0^+ .
\end{equation}
Consequently, for every $\lambda\in\R$ and every $r>3$, neither $x^rh_\lambda(x)$ nor $-x^rh_\lambda(x)$ is completely monotonic on $(0,\infty)$, and $x^rh_0(x)$ is not completely monotonic for any $r>2$. In particular,
\[
\dcm^x[h_\lambda(x)]\le 3\quad(\lambda<0),\qquad \dcm^x[h_0(x)]\le 2,\qquad \dcm^x[-h_\mu(x)]\le 3\quad(\mu\ge 4).
\]
\end{proposition}

The expansion \eqref{eq:laurent} is the one used in~\cite{Pudim}, where it is applied with the exponent $r=4$ only. The bounds follow from it because a completely monotonic function which is not identically zero cannot tend to $0$ at the origin, whereas $x^rh_\lambda(x)\to 0$ as $x\to0^+$ for every $r>3$, and $x^rh_0(x)\to 0$ for every $r>2$. Our main results show that the bound $3$ is attained for $-h_\mu$ and the bound $2$ for $h_0$, whereas the degree of $h_\lambda$ lies strictly between $2$ and $3$ for every $\lambda<0$.

\begin{theorem}\label{thm:main}
Let $\lambda,\mu\in\R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function $x^2h_\lambda(x)$ is completely monotonic on $(0,\infty)$ if and only if $\lambda\le 0$.
\item The function $x^3h_\lambda(x)$ is not completely monotonic on $(0,\infty)$ for any $\lambda$.
\item The function $-x^3h_\mu(x)$ is completely monotonic on $(0,\infty)$ if and only if $\mu\ge 4$.
\end{enumerate}
Consequently,
\begin{gather*}
\dcm^x[-h_\mu(x)]=3\quad\text{for every }\mu\ge 4,\qquad\qquad \dcm^x[h_0(x)]=2,\\
2\le \dcm^x[h_\lambda(x)]<3\quad\text{for every }\lambda<0 .
\end{gather*}
\end{theorem}

\begin{theorem}\label{thm:negative}
The function
\[
\delta(\lambda):=\dcm^x[h_\lambda(x)],\qquad \lambda\le 0,
\]
is continuous and strictly decreasing on $(-\infty,0]$, and
\[
\delta(0)=2,\qquad \lim_{\lambda\to-\infty}\delta(\lambda)=3 .
\]
Consequently, $\delta$ is a bijection from $(-\infty,0]$ onto $[2,3)$. In particular, $2<\delta(\lambda)<3$ for every $\lambda<0$, so that the completely monotonic degree of $h_\lambda$ is not an integer for $\lambda<0$, and every number in $[2,3)$ is the completely monotonic degree of $h_\lambda$ for exactly one $\lambda\le0$.
\end{theorem}

Numerical values of $\delta(\lambda)$ are given in Table~\ref{tab:delta} of Section~\ref{sec:numerics}; for instance $\delta(-1)\approx 2.850$. Theorems~\ref{thm:main} and~\ref{thm:negative} lead to a complete description of the parameters for which a power of $x$ times $h_\lambda$ or $-h_\lambda$ is completely monotonic.

\begin{corollary}\label{cor:all}
Let $r,\lambda,\mu\in\R$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function $-x^rh_\mu(x)$ is completely monotonic on $(0,\infty)$ if and only if $r\le3$ and $\mu\ge4$.
\item The function $x^rh_\lambda(x)$ is completely monotonic on $(0,\infty)$ if and only if $r<3$ and $\lambda\le\Lambda(r)$, where $\Lambda(r):=0$ for $r\le2$ and $\Lambda(r):=\delta^{-1}(r)$ for $2\le r<3$. The function $\Lambda$ is continuous and nonincreasing on $(-\infty,3)$, it is strictly decreasing on $[2,3)$, and $\Lambda(r)\to-\infty$ as $r\to3^-$.
\end{enumerate}
\end{corollary}

\begin{remark}\label{rem:thmA}
(i) For $r=0$, Corollary~\ref{cor:all} is Theorem~A. Our proofs of Theorems~\ref{thm:main} and~\ref{thm:negative} and of Corollary~\ref{cor:all} do not use Theorem~A; in particular, we obtain a new proof of Theorem~A.

(ii) Completely monotonic degrees which are not integers have also appeared very recently in connection with the remainders of Stirling's formula, see the preprint~\cite{Krasniqi}.
\end{remark}

Let us describe the method. In Section~\ref{sec:density} we compute the density $\varphi_\lambda$ in the representation \eqref{eq:bernstein} of $h_\lambda$. It turns out that $(1-e^{-t})\varphi_\lambda(t)$ has an \emph{elementary} second derivative $\sigma_\lambda$, see \eqref{eq:sigma}. By Bernstein's theorem, the statements of Theorem~\ref{thm:main} are equivalent to sign conditions on $\varphi_\lambda''$ and $\varphi_\lambda'''$. In Section~\ref{sec:lemmas} we prove two general criteria which allow one to deduce the signs of the second and third derivatives of a quotient $v(t)/(1-e^{-t})$ from simple properties of $v''$. For the functions at hand these properties reduce to the positivity of three explicit exponential polynomials, which is proved in Section~\ref{sec:elementary} by showing that all their Maclaurin coefficients are nonnegative. Theorem~\ref{thm:main} is proved in Section~\ref{sec:proofmain}, and Theorem~\ref{thm:negative} and Corollary~\ref{cor:all} are proved in Section~\ref{sec:negative}. Section~\ref{sec:numerics} contains numerical values of $\delta(\lambda)$ and some open questions.

\section{Preliminaries}\label{sec:prelim}

For a continuous function $f\colon[0,\infty)\to\R$ of at most polynomial growth we write
\[
\cL[f](x):=\int_0^\infty e^{-xt}f(t)\,\dd t,\qquad x>0,
\]
for its Laplace transform. We shall use freely that $\cL[f*g]=\cL[f]\,\cL[g]$, where $(f*g)(t)=\int_0^tf(s)g(t-s)\,\dd s$, and that a continuous function of polynomial growth is determined by its Laplace transform \cite[Chapter~II, \S 6]{Widder}.

\begin{lemma}\label{lem:bernstein}
Let $f\colon[0,\infty)\to\R$ be continuous and of at most polynomial growth. Then $\cL[f]$ is completely monotonic on $(0,\infty)$ if and only if $f\ge 0$ on $[0,\infty)$.
\end{lemma}

\begin{proof}
If $f\ge0$, then $(-1)^n\cL[f]^{(n)}(x)=\int_0^\infty t^ne^{-xt}f(t)\,\dd t\ge0$. Conversely, let $\cL[f]$ be completely monotonic, and let $\mu$ be the nonnegative measure on $[0,\infty)$ which represents $\cL[f]$ in the sense of \eqref{eq:bernstein}. Write $f=f_+-f_-$ with $f_\pm:=\max\{\pm f,0\}$. The nonnegative measures $f_+(t)\,\dd t$ and $\mu+f_-(t)\,\dd t$ have the same finite Laplace transform on $(0,\infty)$; by the uniqueness part of Bernstein's theorem they coincide. If $f(t_0)<0$ for some $t_0$, then $f<0$ on a nonempty open interval $I$, so that $0=\int_If_+(t)\,\dd t=\mu(I)+\int_If_-(t)\,\dd t>0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:degree}
Let $F\colon(0,\infty)\to\R$ be infinitely differentiable.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x^rF(x)$ is completely monotonic for some $r\ge0$, then $x^sF(x)$ is completely monotonic for every $s\le r$.
\item If $r_n\to r$ and $x^{r_n}F(x)$ is completely monotonic for every $n$, then $x^rF(x)$ is completely monotonic.
\item If $F\not\equiv0$ and $\lim_{x\to0^+}x^rF(x)=0$, then $x^rF(x)$ is not completely monotonic.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $x^sF(x)=x^{-(r-s)}\cdot x^rF(x)$ is a product of two completely monotonic functions, and such a product is completely monotonic by the Leibniz rule.
(b) By the Leibniz rule, for fixed $n\ge 0$ and $x>0$ the derivative $\frac{\dd^n}{\dd x^n}[x^\rho F(x)]$ depends continuously on $\rho$.
(c) A completely monotonic function is nonnegative and nonincreasing. Hence, if $x^rF(x)$ were completely monotonic, then $0\le x_0^rF(x_0)\le\lim_{x\to0^+}x^rF(x)=0$ for every $x_0>0$, that is, $F\equiv0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:laurent}]
The expansion \eqref{eq:laurent} is derived in~\cite{Pudim}; we include the short computation for the convenience of the reader.
From $\psi'(x)=x^{-2}+\psi'(x+1)$, $\psi''(x)=-2x^{-3}+\psi''(x+1)$ and $\psi'(1)=\pi^2/6$ we get, as $x\to0^+$,
\[
\Psi(x)=\frac1{x^4}+\frac{2\psi'(x+1)}{x^2}+[\psi'(x+1)]^2-\frac2{x^3}+\psi''(x+1)=\frac1{x^4}-\frac2{x^3}+\frac{\pi^2}{3x^2}+O\Bigl(\frac1x\Bigr).
\]
On the other hand, since $(x+1)^{-2}=1-2x+3x^2+O(x^3)$,
\[
\frac{x^2+\lambda x+12}{12x^4(x+1)^2}=\frac1{x^4}+\frac{\lambda-24}{12x^3}+\frac{37-2\lambda}{12x^2}+O\Bigl(\frac1x\Bigr).
\]
Subtracting, we obtain \eqref{eq:laurent}. Since $c_0>0$, it follows from \eqref{eq:laurent} that $h_\lambda\not\equiv0$ for every $\lambda\in\R$. If $r>3$, then $x^rh_\lambda(x)\to0$ as $x\to0^+$, so that neither $x^rh_\lambda(x)$ nor $-x^rh_\lambda(x)$ is completely monotonic, by Lemma~\ref{lem:degree}(c). For $\lambda=0$ the same argument applies to every $r>2$. The statements about the degrees follow, because $h_\lambda(\infty)=0$; recall that the functions $h_\lambda$ $(\lambda\le 0)$ and $-h_\mu$ $(\mu\ge4)$ are completely monotonic by Theorem~A, so that their degrees are defined.
\end{proof}

\section{The Bernstein density of \texorpdfstring{$h_\lambda$}{h}}\label{sec:density}

For $t\ge0$ and $\lambda\in\R$ we define
\begin{align}
u(t)&:=\int_0^t(t-s)\Bigl(s\coth\frac s2-2\Bigr)\dd s,\label{eq:u}\\
r_\lambda(t)&:=\frac{t^3}{6}+\frac{\lambda-24}{24}\,t^2+\frac{37-2\lambda}{12}\,t+\frac{3\lambda-50}{12}+\frac{(13-\lambda)\,t+50-3\lambda}{12}\,e^{-t},\label{eq:r}\\
\sigma_\lambda(t)&:=\frac{2t}{e^t-1}-\frac{\lambda}{12}+\Bigl[\frac{t^3}{6}+\Bigl(\frac{\lambda}{24}-2\Bigr)t^2+\Bigl(7-\frac{\lambda}{4}\Bigr)t+\frac{3\lambda}{4}-\frac{43}{3}\Bigr]e^{-t}\label{eq:sigma}\\
&\qquad+\Bigl[\frac{13-\lambda}{3}\,t+\frac{37-2\lambda}{3}\Bigr]e^{-2t},\notag\\
v_\lambda(t)&:=\int_0^t(t-s)\,\sigma_\lambda(s)\,\dd s,\qquad\qquad \varphi_\lambda(t):=\frac{v_\lambda(t)}{1-e^{-t}}\quad(t>0).\label{eq:v}
\end{align}
Here $\frac{2t}{e^t-1}$ is understood to be $2$ at $t=0$, so that $\sigma_\lambda$ is real-analytic on $\R$ and $\sigma_\lambda(0)=0$. A Taylor expansion gives
\begin{equation}\label{eq:sigmataylor}
\sigma_\lambda(t)=\frac{5(4-\lambda)}{72}\,t^3+\frac{135\lambda-704}{1440}\,t^4+O(t^5)\qquad(t\to0).
\end{equation}

\begin{proposition}\label{prop:density}
Let $\lambda\in\R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $v_\lambda(t)=u(t)-(1-e^{-t})\,r_\lambda(t)$ for $t\ge0$.
\item $\varphi_\lambda$ extends to an infinitely differentiable function on $[0,\infty)$, all of whose derivatives are of at most polynomial growth, and
\begin{equation}\label{eq:phitaylor}
\varphi_\lambda(t)=\frac{4-\lambda}{288}\,t^4+O(t^5)\qquad(t\to0^+).
\end{equation}
\item For $x>0$ and $j\in\{0,1,2,3\}$,
\begin{equation}\label{eq:laplace}
x^{j}\,h_\lambda(x)=\int_0^\infty e^{-xt}\,\varphi_\lambda^{(j)}(t)\,\dd t .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Put $g(t):=t/(1-e^{-t})$. For $x>0$ we have the classical formulas \cite[6.4.1 and 6.4.10]{AS}
\[
\psi'(x)=\sum_{k=0}^\infty\frac1{(x+k)^2}=\int_0^\infty g(t)\,e^{-xt}\,\dd t,\qquad \psi''(x)=-\int_0^\infty t\,g(t)\,e^{-xt}\,\dd t .
\]
Hence $\Psi=\cL[q]$ with $q:=g*g-t\,g$, a continuous function on $[0,\infty)$ with $q(t)=O(t^3)$ as $t\to\infty$. The recurrence relations $\psi'(x+1)=\psi'(x)-x^{-2}$ and $\psi''(x+1)=\psi''(x)+2x^{-3}$ give
\begin{equation}\label{eq:difference}
\Psi(x)-\Psi(x+1)=\frac{2\psi'(x)}{x^2}-\frac{2}{x^3}-\frac1{x^4}.
\end{equation}
The left-hand side of \eqref{eq:difference} equals $\cL[(1-e^{-t})q(t)](x)$. Since $2g(s)-s-2=s\coth\frac s2-2$, we have $u=t*(2g-t-2)$, so that the right-hand side of \eqref{eq:difference} equals $x^{-2}\,\cL[2g-t-2](x)=\cL[u](x)$. By uniqueness of the Laplace transform,
\begin{equation}\label{eq:q}
(1-e^{-t})\,q(t)=u(t),\qquad t\ge0 .
\end{equation}
Next, the partial fraction decomposition
\[
\frac{x^2+\lambda x+12}{12x^4(x+1)^2}=\frac1{x^4}+\frac{\lambda-24}{12x^3}+\frac{37-2\lambda}{12x^2}+\frac{3\lambda-50}{12x}+\frac{50-3\lambda}{12(x+1)}+\frac{13-\lambda}{12(x+1)^2}
\]
shows that the rational function in \eqref{eq:h} is equal to $\cL[r_\lambda]$. Therefore $h_\lambda=\cL[q-r_\lambda]$, and by \eqref{eq:q}
\[
(1-e^{-t})\bigl(q(t)-r_\lambda(t)\bigr)=u(t)-(1-e^{-t})\,r_\lambda(t)=:\tilde v_\lambda(t).
\]
We have $\tilde v_\lambda(0)=0$ and $\tilde v_\lambda'(0)=u'(0)-r_\lambda(0)=0$. Moreover, $u''(t)=t\coth\frac t2-2=t-2+\frac{2t}{e^t-1}$, and a direct computation shows that $\tilde v_\lambda''=u''-[(1-e^{-t})r_\lambda]''=\sigma_\lambda$. Hence $\tilde v_\lambda=v_\lambda$, which is (i), and $q-r_\lambda=\varphi_\lambda$ on $(0,\infty)$, which gives \eqref{eq:laplace} for $j=0$.

(ii) By \eqref{eq:sigmataylor}, $v_\lambda$ is real-analytic on $\R$ with $v_\lambda(t)=\frac{4-\lambda}{288}t^5+O(t^6)$ as $t\to0$. Since $t/(1-e^{-t})$ is analytic near $0$, so is $\varphi_\lambda(t)=\frac{v_\lambda(t)}{t}\cdot\frac{t}{1-e^{-t}}$, and \eqref{eq:phitaylor} follows. All derivatives of $\sigma_\lambda$ are bounded on $[0,\infty)$, hence $v_\lambda$ and all its derivatives are $O(1+t^2)$; since all derivatives of $(1-e^{-t})^{-1}$ are bounded on $[1,\infty)$, the derivatives of $\varphi_\lambda$ are of at most polynomial growth.

(iii) By (ii), $\varphi_\lambda^{(i)}(0)=0$ for $0\le i\le 3$. Thus \eqref{eq:laplace} for $j=1,2,3$ follows from the case $j=0$ by integration by parts.
\end{proof}

\begin{remark}\label{rem:polylog}
Since $s\coth\frac s2\ge2$ for $s>0$, we have $u\ge0$, and \eqref{eq:q} shows at once that the density $q$ of $\Psi$ is nonnegative; this gives a short proof of the well-known fact that $\Psi$ is completely monotonic. The function $u$ can also be written in closed form: with the polylogarithms $\Li_s(z)=\sum_{k\ge1}z^k/k^s$,
\[
u(t)=\frac{t^3}{6}-t^2+\frac{\pi^2}{3}\,t-4\zeta(3)+2t\,\Li_2(e^{-t})+4\,\Li_3(e^{-t}),\qquad t\ge 0,
\]
as one checks by differentiating twice. We shall not need this formula.
\end{remark}

The dependence of $\varphi_\lambda$ on $\lambda$ is very simple.

\begin{lemma}\label{lem:lambda}
For all $\lambda\in\R$ and $t\ge0$,
\begin{equation}\label{eq:philambda}
\varphi_\lambda''(t)=\varphi_0''(t)-\frac{\lambda}{12}\bigl[1-(1+t)e^{-t}\bigr],\qquad \varphi_\lambda'''(t)=\varphi_0'''(t)-\frac{\lambda}{12}\,t\,e^{-t}.
\end{equation}
Moreover, $\varphi_\lambda'''(t)=\frac{4-\lambda}{12}\,t+O(t^2)$ as $t\to0^+$.
\end{lemma}

\begin{proof}
We have $h_\lambda(x)-h_0(x)=-\frac{\lambda}{12}\,x^{-3}(x+1)^{-2}$, and $x^{-1}(x+1)^{-2}=\cL[1-(1+t)e^{-t}](x)$, $(x+1)^{-2}=\cL[te^{-t}](x)$. Now \eqref{eq:philambda} follows from \eqref{eq:laplace} with $j=2,3$ and the uniqueness of the Laplace transform. The last assertion follows from \eqref{eq:phitaylor}.
\end{proof}

\section{Two positivity lemmas}\label{sec:lemmas}

Throughout this section, $v\colon[0,\infty)\to\R$ is three times continuously differentiable with $v(0)=v'(0)=0$, and
\[
\sigma:=v'',\qquad \varphi(t):=\frac{v(t)}{1-e^{-t}}\quad(t>0).
\]
For fixed $t>0$ we abbreviate $z:=e^{-t}\in(0,1)$.

\begin{lemma}\label{lem:identities}
For every $t>0$,
\begin{align}
(1-z)^3\,\varphi''(t)&=(1-z)^2\sigma(t)-z\int_0^t\bigl[2(1-z)-(1+z)(t-s)\bigr]\sigma(s)\,\dd s,\label{eq:id2}\\
(1-z)^4\,\varphi'''(t)&=(1-z)^3\sigma'(t)-3z(1-z)^2\sigma(t)\label{eq:id3}\\
&\qquad+z\int_0^t\bigl[3(1-z^2)-(1+4z+z^2)(t-s)\bigr]\sigma(s)\,\dd s.\notag
\end{align}
\end{lemma}

\begin{proof}
Let $w(t):=1-e^{-t}$. Then $w'=z$ and $w''=-z$, whence
\[
\Bigl(\frac1w\Bigr)'=-\frac{z}{w^2},\qquad \Bigl(\frac1w\Bigr)''=\frac{z(1+z)}{w^3},\qquad \Bigl(\frac1w\Bigr)'''=-\frac{z(1+4z+z^2)}{w^4}.
\]
By the Leibniz rule,
\begin{align*}
w^3\varphi''&=w^2v''-2zw\,v'+z(1+z)\,v,\\
w^4\varphi'''&=w^3v'''-3zw^2v''+3z(1+z)w\,v'-z(1+4z+z^2)\,v .
\end{align*}
It remains to insert $v'(t)=\int_0^t\sigma(s)\,\dd s$ and $v(t)=\int_0^t(t-s)\sigma(s)\,\dd s$.
\end{proof}

\begin{lemma}\label{lem:second}
Assume that $\sigma\ge0$ on $[0,\infty)$ and that $s\mapsto e^{s}\sigma(s)$ is nondecreasing on $[0,\infty)$. Then, for every $t>0$,
\begin{equation}\label{eq:second}
(1-e^{-t})^3\,\varphi''(t)\ \ge\ (1+e^{-t})\Bigl(1-e^{-(t-2\tanh(t/2))}\Bigr)\,\sigma(t)\ \ge0 .
\end{equation}
In particular, $\varphi''(t)>0$ whenever $\sigma(t)>0$.
\end{lemma}

\begin{proof}
Fix $t>0$ and put $T:=\tanh(t/2)=\frac{1-z}{1+z}$. The kernel $k(s):=2(1-z)-(1+z)(t-s)$ in \eqref{eq:id2} is negative for $s<t-2T$ and nonnegative for $t-2T\le s\le t$; note that $0<2T<t$. Since $\sigma\ge0$, and since $\sigma(s)\le e^{t-s}\sigma(t)$ for $s\le t$ by assumption,
\begin{align*}
\int_0^tk(s)\sigma(s)\,\dd s&\le\int_{t-2T}^tk(s)\sigma(s)\,\dd s\le\sigma(t)\int_0^{2T}\bigl[2(1-z)-(1+z)y\bigr]e^{y}\,\dd y\\
&=\sigma(t)\bigl[(1+z)(e^{2T}-1)-2(1-z)\bigr].
\end{align*}
Inserting this into \eqref{eq:id2} we obtain
\[
(1-z)^3\varphi''(t)\ge\sigma(t)\bigl[(1-z)^2+2z(1-z)-z(1+z)(e^{2T}-1)\bigr]=\sigma(t)\,(1+z)\bigl(1-z\,e^{2T}\bigr),
\]
which is \eqref{eq:second}, because $z\,e^{2T}=e^{-(t-2\tanh(t/2))}<1$.
\end{proof}

\begin{lemma}\label{lem:third}
Assume that $\sigma\ge0$ and that $\sigma$ is nondecreasing on $[0,\infty)$. Then, for every $t>0$,
\begin{equation}\label{eq:third}
(1-z)^4\,\varphi'''(t)\ \ge\ (1-z)^3\sigma'(t)-z\,\sigma(t)\,\max\bigl\{3(1-z)^2,\;K(t)\bigr\},
\end{equation}
where
\begin{equation}\label{eq:K}
K(t):=3(1-z)^2-3(1-z^2)\,t+\frac{1+4z+z^2}{2}\,t^2,\qquad z=e^{-t}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $t>0$. The kernel $\kappa(s):=3(1-z^2)-(1+4z+z^2)(t-s)$ in \eqref{eq:id3} is increasing in $s$, we have $\kappa(t)>0$, and
\[
J:=\int_0^t\kappa(s)\,\dd s=3(1-z^2)\,t-\frac{1+4z+z^2}{2}\,t^2=3(1-z)^2-K(t).
\]
We claim that
\begin{equation}\label{eq:cheb}
\int_0^t\kappa(s)\sigma(s)\,\dd s\ \ge\ \min\{0,\;\sigma(t)\,J\}.
\end{equation}
If $\kappa\ge0$ on $[0,t]$, the integral is nonnegative. Otherwise there is $s_*\in(0,t)$ such that $\kappa\le0$ on $[0,s_*]$ and $\kappa\ge0$ on $[s_*,t]$. As $\sigma$ is nondecreasing, $\kappa(s)\,[\sigma(s)-\sigma(s_*)]\ge0$ for all $s\in[0,t]$, hence $\int_0^t\kappa\sigma\ge\sigma(s_*)\,J$, and \eqref{eq:cheb} follows from $0\le\sigma(s_*)\le\sigma(t)$. Inserting \eqref{eq:cheb} into \eqref{eq:id3} we get
\[
(1-z)^4\varphi'''(t)\ge(1-z)^3\sigma'(t)-z\,\sigma(t)\bigl[3(1-z)^2+\max\{0,-J\}\bigr],
\]
which is \eqref{eq:third}.
\end{proof}

\section{Three exponential polynomials}\label{sec:elementary}

Consider the functions
\begin{align}
G_1(t)&:=3(t^2-8t+18)\,e^{4t}-2(3t^2-5t+72)\,e^{3t}\label{eq:G1}\\
&\qquad+(3t^2+28t+138)\,e^{2t}-2(13t+24)\,e^{t},\notag\\
G_2(t)&:=(t^3-14t^2+70t-122)\,e^{3t}+(t^3-5t^2+64t+120)\,e^{2t}\label{eq:G2}\\
&\qquad-(2t^3-19t^2+68t-78)\,e^{t}-2(9t+38),\notag\\
G_3(t)&:=(t^3-15t^2+76t-122)\,e^{4t}-(3t^3-38t^2+150t-446)\,e^{3t}\label{eq:G3}\\
&\qquad+(3t^3-43t^2+60t-624)\,e^{2t}-(t^3-14t^2-50t-398)\,e^{t}\notag\\
&\qquad-2(18t+49).\notag
\end{align}

\begin{lemma}\label{lem:G}
For $j\in\{1,2,3\}$ let $G_j(t)=\sum_{n\ge0}g^{(j)}_n\,t^n/n!$ be the Maclaurin expansion of $G_j$. Then $g^{(j)}_n\ge0$ for all $n\ge 0$. More precisely, $g^{(1)}_n=g^{(3)}_n=0$ for $n\le3$, $g^{(2)}_n=0$ for $n\le 4$, and all other coefficients are positive. In particular, $G_j(t)>0$ for all $t>0$, and
\begin{equation}\label{eq:Gsmall}
G_1(t)=5t^4+O(t^5),\quad G_2(t)=\tfrac{41}{60}\,t^5+O(t^6),\quad G_3(t)=\tfrac12\,t^4+O(t^5)\quad(t\to0).
\end{equation}
\end{lemma}

\begin{table}[ht]
\centering
\begin{tabular}{rrrr}
\toprule
$n$ & $g^{(1)}_n$ & $g^{(2)}_n$ & $g^{(3)}_n$\\
\midrule
 4 & 120 & 0 & 12\\
 5 & 1192 & 82 & 180\\
 6 & 7236 & 870 & 3588\\
 7 & 34508 & 5174 & 36036\\
 8 & 141072 & 23404 & 258764\\
 9 & 512832 & 89922 & 1537956\\
10 & 1679052 & 309090 & 8107524\\
11 & 4937956 & 977302 & 39350916\\
12 & 12868056 & 2890200 & 179773164\\
13 & 29596280 & 8092322 & 783812484\\
14 & 69128628 & 21741502 & 3291192932\\
15 & 282798204 & 57313974 & 13390795620\\
\bottomrule
\end{tabular}
\caption{The Maclaurin coefficients $g^{(j)}_n$ of $G_j$ for $4\le n\le 15$.}\label{tab:g}
\end{table}

\begin{proof}
For an integer $k\ge0$ and a real number $a\ne0$, the coefficient of $t^n/n!$ in the Maclaurin expansion of $t^ke^{at}$ is $n(n-1)\cdots(n-k+1)\,a^{n-k}$. Applying this to the terms of \eqref{eq:G1}--\eqref{eq:G3}, and noting that the terms $-2(9t+38)$ and $-2(18t+49)$ only contribute to the coefficients with $n\le1$, we find, for $n\ge2$,
\begin{align*}
g^{(1)}_n&=3\cdot4^{\,n-2}\,(n^2-33n+288)-2\cdot3^{\,n-1}\,(n^2-6n+216)\\
&\qquad+2^{\,n-2}\,(3n^2+53n+552)-2(13n+24),\\
g^{(2)}_n&=3^{\,n-3}\,\alpha_2(n)+2^{\,n-3}\,\beta_2(n)-\gamma_2(n),\\
g^{(3)}_n&=4^{\,n-3}\,\alpha_3(n)-3^{\,n-3}\,\beta_3(n)+2^{\,n-3}\,\gamma_3(n)-\delta_3(n),
\end{align*}
where
\begin{align*}
\alpha_2(n)&=n^3-45n^2+674n-3294=(n-14)(n-15)(n-16)+66,\\
\beta_2(n)&=n^3-13n^2+268n+960,\qquad \gamma_2(n)=2n^3-25n^2+91n-78,\\
\alpha_3(n)&=n^3-63n^2+1278n-7808=(n-21)^3-45(n-21)+508,\\
\beta_3(n)&=3n^3-123n^2+1470n-12042,\qquad \gamma_3(n)=3n^3-95n^2+332n-4992,\\
\delta_3(n)&=n^3-17n^2-34n-398 .
\end{align*}
One reads off from \eqref{eq:G1}--\eqref{eq:G3} that $G_j(0)=G_j'(0)=0$ for $j=1,2,3$. A direct evaluation of the above formulas shows that $g^{(1)}_n=g^{(3)}_n=0$ for $n\in\{2,3\}$ and $g^{(2)}_n=0$ for $n\in\{2,3,4\}$, and gives the values listed in Table~\ref{tab:g}, which are positive except for $g^{(2)}_4=0$. It remains to treat the indices $n\ge16$.

\emph{The coefficients $g^{(1)}_n$.} Let $n\ge16$. Then $(4/3)^{n-2}\ge(4/3)^{14}>51$. Moreover, $n^2-33n+288>0$ and
\[
51\,(n^2-33n+288)-2\,(n^2-6n+216)=49n^2-1671n+14256>0\qquad\text{for all real } n,
\]
because the discriminant of the last quadratic is $-1935$. Hence
\[
3\cdot4^{\,n-2}(n^2-33n+288)=3^{\,n-1}\bigl(\tfrac43\bigr)^{n-2}(n^2-33n+288)>2\cdot3^{\,n-1}(n^2-6n+216).
\]
Since also $2^{\,n-2}(3n^2+53n+552)>2(13n+24)$, we get $g^{(1)}_n>0$.

\emph{The coefficients $g^{(2)}_n$.} Let $n\ge 16$. Then $\alpha_2(n)\ge66$ and $\beta_2(n)>0$, so that
\[
g^{(2)}_n>2^{\,n-3}\beta_2(n)-\gamma_2(n)\ge 4\beta_2(n)-\gamma_2(n)=2n^3-27n^2+981n+3918>0 ,
\]
because $2n^2-27n+981>0$ for all real $n$.

\emph{The coefficients $g^{(3)}_n$.} Let $n\ge16$. Since $m^3-45m+324=(m+9)(m^2-9m+36)\ge0$ for $m\ge-9$, we have $\alpha_3(n)\ge 508-324=184$. Next, $3n^3-\beta_3(n)=123n^2-1470n+12042>0$, so that $\beta_3(n)<3n^3$; moreover, $\beta_3(n)<0$ for $16\le n\le 28$, as one checks directly. From $\gamma_3(n+1)-\gamma_3(n)=9n^2-181n+240$, which is negative for $2\le n\le18$ and positive for $n\ge 19$, we get $\gamma_3(n)\ge\gamma_3(19)=-12402$. Finally, $\delta_3(n)<n^3$. Consequently, for $16\le n\le28$,
\[
g^{(3)}_n\ge184\cdot4^{\,n-3}-12402\cdot2^{\,n-3}-n^3\ge 2^{13}\bigl(184\cdot2^{13}-12402\bigr)-28^3>0 ;
\]
here we used that $y\mapsto y\,(184y-12402)$ is increasing for $y\ge2^{13}$. For $n\ge29$ we have $12402<29^3\le n^3$, hence $12402\cdot2^{\,n-3}+n^3\le2n^3\cdot3^{\,n-3}$, and therefore
\[
g^{(3)}_n\ge184\cdot4^{\,n-3}-5n^3\cdot3^{\,n-3}=3^{\,n-3}\Bigl[184\bigl(\tfrac43\bigr)^{n-3}-5n^3\Bigr]>0 .
\]
Indeed, $184\,(4/3)^{26}>184\cdot1700>5\cdot29^3$, and if $184\,(4/3)^{n-3}>5n^3$ for some $n\ge 29$, then $184\,(4/3)^{n-2}>\frac43\cdot5n^3>5(n+1)^3$, because $(1+\frac1n)^3<\frac43$ for $n\ge10$.

Finally, \eqref{eq:Gsmall} follows from $g^{(1)}_4=120$, $g^{(2)}_5=82$ and $g^{(3)}_4=12$.
\end{proof}

We now relate $G_1,G_2,G_3$ to the functions of Section~\ref{sec:density}. Put
\begin{equation}\label{eq:eta}
\eta(t):=-\sigma_4(t)=\frac13-\frac{2t}{e^t-1}-\Bigl(\frac{t^3}{6}-\frac{11}{6}\,t^2+6t-\frac{34}{3}\Bigr)e^{-t}-\Bigl(3t+\frac{29}{3}\Bigr)e^{-2t},
\end{equation}
so that
\[
\eta'(t)=\frac{2\,[(t-1)e^t+1]}{(e^t-1)^2}+\Bigl(\frac{t^3}{6}-\frac73\,t^2+\frac{29}{3}\,t-\frac{52}{3}\Bigr)e^{-t}+\Bigl(6t+\frac{49}{3}\Bigr)e^{-2t}.
\]

\begin{lemma}\label{lem:Gid}
For all $t>0$, with $K$ as in \eqref{eq:K},
\begin{align}
\frac{\dd}{\dd t}\bigl[e^{t}\sigma_0(t)\bigr]&=\frac{G_1(t)}{6\,e^{2t}(e^t-1)^2},\label{eq:Gid1}\\
(1-e^{-t})\,\eta'(t)-3e^{-t}\,\eta(t)&=\frac{G_2(t)}{6\,e^{3t}(e^t-1)},\label{eq:Gid2}\\
3(1-e^{-t})^3\,\eta'(t)-e^{-t}K(t)&=\frac{G_3(t)}{2\,e^{5t}}.\label{eq:Gid3}
\end{align}
\end{lemma}

\begin{proof}
These are identities between explicit elementary functions, which are verified by expanding both sides. For instance, by \eqref{eq:sigma},
\[
\frac{\dd}{\dd t}\bigl[e^{t}\sigma_0(t)\bigr]=\frac{2e^t(e^t-1-t)}{(e^t-1)^2}+\frac{t^2}{2}-4t+7-\Bigl(\frac{13}{3}\,t+8\Bigr)e^{-t},
\]
and multiplying by $6e^{2t}(e^t-1)^2$ and collecting the coefficients of $e^{4t}$, $e^{3t}$, $e^{2t}$ and $e^{t}$ gives \eqref{eq:G1}. The identities \eqref{eq:Gid2} and \eqref{eq:Gid3} are checked in the same way.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proofmain}

We first record the behaviour of $\varphi_0''$ and $\varphi_0'''$ at infinity.

\begin{lemma}\label{lem:infinity}
As $t\to\infty$,
\[
\varphi_0''(t)=O\bigl(t^3e^{-t}\bigr)\qquad\text{and}\qquad \varphi_0'''(t)=-\frac{t^3}{6}\,e^{-t}\bigl(1+O(t^{-1})\bigr).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:sigma}, $\sigma_0(t)=O(t^3e^{-t})$ and $\sigma_0'(t)=-\frac{t^3}{6}e^{-t}+O(t^2e^{-t})$ as $t\to\infty$. In particular $\sigma_0$ is integrable on $(0,\infty)$, so that $v_0'(t)=\int_0^t\sigma_0=O(1)$ and $v_0(t)=O(t)$. We apply Lemma~\ref{lem:identities} to $v=v_0$, in the form displayed in its proof: with $z=e^{-t}$,
\begin{align*}
(1-z)^3\varphi_0''&=(1-z)^2\sigma_0-2z(1-z)\,v_0'+z(1+z)\,v_0=O(t^3e^{-t}),\\
(1-z)^4\varphi_0'''&=(1-z)^3\sigma_0'-3z(1-z)^2\sigma_0+3z(1-z^2)\,v_0'-z(1+4z+z^2)\,v_0\\
&=-\frac{t^3}{6}\,e^{-t}+O(t^2e^{-t}).\qedhere
\end{align*}
\end{proof}

\begin{proposition}\label{prop:A}
$\varphi_0''(t)>0$ for all $t>0$.
\end{proposition}

\begin{proof}
By \eqref{eq:Gid1} and Lemma~\ref{lem:G}, the function $t\mapsto e^t\sigma_0(t)$ is strictly increasing on $[0,\infty)$. As it vanishes at $t=0$, we have $\sigma_0>0$ on $(0,\infty)$. Thus $v=v_0$ satisfies the assumptions of Lemma~\ref{lem:second}, and \eqref{eq:second} yields $\varphi_0''(t)>0$ for $t>0$.
\end{proof}

\begin{proposition}\label{prop:B}
$\varphi_4'''(t)<0$ for all $t>0$.
\end{proposition}

\begin{proof}
Let $\eta=-\sigma_4$ be as in \eqref{eq:eta}. By \eqref{eq:Gid2} and Lemma~\ref{lem:G},
\begin{equation}\label{eq:etaratio}
\frac{\dd}{\dd t}\,\frac{\eta(t)}{(1-e^{-t})^3}=\frac{(1-e^{-t})\,\eta'(t)-3e^{-t}\eta(t)}{(1-e^{-t})^4}>0\qquad(t>0).
\end{equation}
By \eqref{eq:sigmataylor}, $\eta(t)=\frac{41}{360}t^4+O(t^5)$, so that $\eta(t)/(1-e^{-t})^3\to0$ as $t\to0^+$. Hence $\eta>0$ on $(0,\infty)$, and then \eqref{eq:etaratio} gives $\eta'>3e^{-t}\eta/(1-e^{-t})>0$. So $\eta$ is positive and increasing on $(0,\infty)$, and since $\eta(t)\to\frac13$ as $t\to\infty$ by \eqref{eq:eta},
\begin{equation}\label{eq:etabounds}
0<\eta(t)<\tfrac13\qquad(t>0).
\end{equation}
We now apply Lemma~\ref{lem:third} to $v=-v_4$, for which $\sigma=\eta$ and $\varphi=-\varphi_4$. Fix $t>0$ and let $z=e^{-t}$. If $K(t)\le3(1-z)^2$, then \eqref{eq:third} and \eqref{eq:etaratio} give
\[
-(1-z)^4\varphi_4'''(t)\ge(1-z)^2\bigl[(1-z)\eta'(t)-3z\,\eta(t)\bigr]>0 .
\]
If $K(t)>3(1-z)^2$, then $K(t)>0$, and \eqref{eq:third}, \eqref{eq:etabounds}, \eqref{eq:Gid3} and Lemma~\ref{lem:G} give
\[
-(1-z)^4\varphi_4'''(t)\ge(1-z)^3\eta'(t)-z\,\eta(t)K(t)>\frac13\bigl[3(1-z)^3\eta'(t)-zK(t)\bigr]=\frac{G_3(t)}{6\,e^{5t}}>0 .
\]
In both cases $\varphi_4'''(t)<0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:density} and Lemma~\ref{lem:bernstein}, for $j\in\{2,3\}$ the function $x^jh_\lambda(x)$ (respectively $-x^jh_\lambda(x)$) is completely monotonic if and only if $\varphi_\lambda^{(j)}\ge0$ (respectively $\varphi_\lambda^{(j)}\le0$) on $[0,\infty)$.

(a) By \eqref{eq:philambda}, $\varphi_\lambda''(t)=\varphi_0''(t)-\frac{\lambda}{12}[1-(1+t)e^{-t}]$, and $1-(1+t)e^{-t}>0$ for $t>0$. If $\lambda\le0$, then $\varphi_\lambda''\ge0$ by Proposition~\ref{prop:A}. If $\lambda>0$, then $\varphi_\lambda''(t)\to-\frac{\lambda}{12}<0$ as $t\to\infty$ by Lemma~\ref{lem:infinity}.

(b) By \eqref{eq:philambda} and Lemma~\ref{lem:infinity}, $\varphi_\lambda'''(t)=\varphi_0'''(t)-\frac{\lambda}{12}te^{-t}=-\frac{t^3}{6}e^{-t}(1+O(t^{-1}))$ as $t\to\infty$, for every $\lambda\in\R$. Hence $\varphi_\lambda'''(t)<0$ for all sufficiently large $t$.

(c) By \eqref{eq:philambda}, $-\varphi_\mu'''(t)=-\varphi_4'''(t)+\frac{\mu-4}{12}\,te^{-t}$. If $\mu\ge4$, this is nonnegative by Proposition~\ref{prop:B}. If $\mu<4$, then $-\varphi_\mu'''(t)=\frac{\mu-4}{12}\,t+O(t^2)<0$ for small $t>0$ by Lemma~\ref{lem:lambda}.

It remains to prove the statements about the degrees; recall that $h_\lambda(\infty)=0$. Let $\mu\ge4$. By (c) and Lemma~\ref{lem:degree}(a), $-h_\mu$ is completely monotonic and $\dcm^x[-h_\mu(x)]\ge3$; the reverse inequality holds because $-x^rh_\mu(x)$ is not completely monotonic for $r>3$, by Proposition~\ref{prop:laurent}. Similarly, $h_0$ is completely monotonic and $\dcm^x[h_0(x)]\ge2$ by (a), and $x^rh_0(x)$ is not completely monotonic for $r>2$ by Proposition~\ref{prop:laurent}; hence $\dcm^x[h_0(x)]=2$. Finally, let $\lambda<0$. Then $h_\lambda$ is completely monotonic and $\dcm^x[h_\lambda(x)]\ge2$ by (a). By Lemma~\ref{lem:degree}(a),(b), the set of all $r\ge0$ such that $x^rh_\lambda(x)$ is completely monotonic is a closed interval containing $0$, and by part (b) of the theorem it does not contain $3$; hence $\dcm^x[h_\lambda(x)]<3$.
\end{proof}

\begin{remark}\label{rem:pole}
Part (b) of Theorem~\ref{thm:main} can also be understood without computing the density. The function $h_\lambda$ is meromorphic in the complex plane, with poles at most at $x=0,-1,-2,\dots$, and by \eqref{eq:laurent} the function $x^3h_\lambda(x)$ is holomorphic at $x=0$. Suppose that $x^3h_\lambda(x)$ had a representation \eqref{eq:bernstein} with a nonnegative measure $\mu$. By a classical theorem on Laplace transforms of nonnegative measures (see \cite[Chapter~II, \S 5]{Widder}), the real point on the axis of convergence is a singularity of the transform; hence the integral would converge for all $x>-1$, and $x^3h_\lambda(x)$ would be positive on $(-1,0)$. But $\Psi(x)\sim(x+1)^{-4}$ as $x\to-1$, so that $x^3h_\lambda(x)\to-\infty$ as $x\to-1^+$. Thus the obstruction to the complete monotonicity of $x^3h_\lambda(x)$ is the pole of $\Psi$ at $x=-1$. For $-x^3h_\mu(x)$ the sign is the favourable one, in accordance with Theorem~\ref{thm:main}(c).
\end{remark}

\section{Proofs of Theorem~\ref{thm:negative} and Corollary~\ref{cor:all}}\label{sec:negative}

For $0<\nu\le1$ and a continuous function $f$ on $[0,\infty)$ of at most polynomial growth, let
\[
(I^\nu f)(t):=\frac1{\Gamma(\nu)}\int_0^t(t-s)^{\nu-1}f(s)\,\dd s,\qquad t\ge0,
\]
be its Riemann--Liouville fractional integral; it is again continuous and of at most polynomial growth. We shall use two standard properties of these operators, which follow from Fubini's theorem and the Gamma and Beta integrals:
\begin{equation}\label{eq:RL}
\cL[I^\nu f](x)=x^{-\nu}\,\cL[f](x)\quad(x>0),\qquad\quad I^{\alpha}I^{\beta}f=I^{\alpha+\beta}f\quad(\alpha,\beta>0,\ \alpha+\beta\le1).
\end{equation}
By \eqref{eq:laplace} and \eqref{eq:RL}, $x^{3-\nu}h_\lambda(x)=\cL[I^\nu\varphi_\lambda'''](x)$ for $x>0$ and $0<\nu\le1$, so that Lemma~\ref{lem:bernstein} gives, for $0<\nu\le 1$,
\begin{equation}\label{eq:fraccrit}
x^{3-\nu}h_\lambda(x)\ \text{is completely monotonic on }(0,\infty)\iff I^\nu\varphi_\lambda'''\ge0\ \text{on }(0,\infty).
\end{equation}
Throughout this section we use the following notation: for $\lambda\le0$, $0<\nu\le1$ and $t>0$,
\[
f_\lambda:=\varphi_\lambda''',\qquad \mathcal I^\lambda_\nu(t):=\int_0^t(t-s)^{\nu-1}f_\lambda(s)\,\dd s=\Gamma(\nu)\,(I^\nu f_\lambda)(t),
\]
and
\[
B_\nu(t):=\int_0^t(t-s)^{\nu-1}s\,e^{-s}\,\dd s .
\]
Clearly $B_\nu>0$ on $(0,\infty)$, and \eqref{eq:philambda} gives
\begin{equation}\label{eq:Ilambda}
\mathcal I^{\lambda'}_\nu=\mathcal I^{\lambda}_\nu-\frac{\lambda'-\lambda}{12}\,B_\nu\qquad(\lambda,\lambda'\le0).
\end{equation}
Let $\lambda\le0$. By Theorem~\ref{thm:main}, $h_\lambda$ is completely monotonic, $\delta(0)=2$, and $2\le\delta(\lambda)<3$ if $\lambda<0$. By Lemma~\ref{lem:degree}(a),(b), for $r\ge0$ the function $x^rh_\lambda(x)$ is completely monotonic if and only if $r\le\delta(\lambda)$. Together with \eqref{eq:fraccrit} this shows that
\begin{equation}\label{eq:nustar}
\bigl\{\nu\in(0,1]:\ \mathcal I^\lambda_\nu\ge0\ \text{on }(0,\infty)\bigr\}=[\nu^*(\lambda),1],\qquad\text{where}\quad \nu^*(\lambda):=3-\delta(\lambda)\in(0,1].
\end{equation}

\begin{lemma}\label{lem:frac}
Let $\lambda\le0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The function $(\nu,t)\mapsto\mathcal I^\lambda_\nu(t)$ is continuous on $(0,1]\times(0,\infty)$.
\item There is $s_1>0$ such that $\mathcal I^\lambda_\nu(t)>0$ for all $\nu\in(0,1]$ and all $t\in(0,s_1]$. Moreover, for every $\nu\in(0,1]$,
\[
\lim_{t\to0^+}\frac{\mathcal I^\lambda_\nu(t)}{B_\nu(t)}=\frac{4-\lambda}{12}.
\]
\item For every $\nu_0\in(0,1]$,
\[
\lim_{t\to\infty}t^{1-\nu}\,\mathcal I^\lambda_\nu(t)=-\frac{\lambda}{12}\qquad\text{and}\qquad \lim_{t\to\infty}t^{1-\nu}B_\nu(t)=1,
\]
uniformly with respect to $\nu\in[\nu_0,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:density}(ii), Lemma~\ref{lem:lambda} and Lemma~\ref{lem:infinity}, the function $f_\lambda$ is continuous on $[0,\infty)$, $f_\lambda(t)=\frac{4-\lambda}{12}\,t+O(t^2)$ as $t\to0^+$, and $f_\lambda(t)=O(t^3e^{-t})$ as $t\to\infty$; in particular, $f_\lambda$ is bounded. Moreover, since $\varphi_\lambda''(0)=0$ by \eqref{eq:phitaylor}, it follows from \eqref{eq:philambda} and Lemma~\ref{lem:infinity} that
\begin{equation}\label{eq:intf}
\int_0^\infty f_\lambda(s)\,\dd s=\lim_{t\to\infty}\varphi_\lambda''(t)=-\frac{\lambda}{12}.
\end{equation}

(i) Let $(\nu_k,t_k)\to(\nu,t)$ in $(0,1]\times(0,\infty)$. We have
\[
\mathcal I^\lambda_{\nu_k}(t_k)=\int_0^\infty y^{\nu_k-1}f_\lambda(t_k-y)\,\mathbf 1_{(0,t_k)}(y)\,\dd y .
\]
The integrands converge at every point $y\ne t$, and for all sufficiently large $k$ they are bounded in absolute value by the integrable function $\sup|f_\lambda|\cdot\max\{y^{\nu/2-1},1\}\,\mathbf 1_{(0,t+1)}(y)$. Hence $\mathcal I^\lambda_{\nu_k}(t_k)\to\mathcal I^\lambda_{\nu}(t)$ by the dominated convergence theorem.

(ii) Choose $s_1>0$ such that $f_\lambda>0$ on $(0,s_1]$; then $\mathcal I^\lambda_\nu(t)>0$ for $0<t\le s_1$. We have $\int_0^t(t-s)^{\nu-1}s\,\dd s=\frac{t^{\nu+1}}{\nu(\nu+1)}$ and $\int_0^t(t-s)^{\nu-1}s^2\,\dd s\le t^{\nu+2}/\nu$. Therefore the expansions $f_\lambda(s)=\frac{4-\lambda}{12}\,s+O(s^2)$ and $s\,e^{-s}=s+O(s^2)$ give
\[
\mathcal I^\lambda_\nu(t)=\frac{4-\lambda}{12}\cdot\frac{t^{\nu+1}}{\nu(\nu+1)}+O(t^{\nu+2}),\qquad B_\nu(t)=\frac{t^{\nu+1}}{\nu(\nu+1)}+O(t^{\nu+2})\qquad(t\to0^+).
\]

(iii) Let $g$ be one of the functions $f_\lambda$ and $s\mapsto s\,e^{-s}$. Then $g$ is continuous on $[0,\infty)$ and $g(s)=O(s^3e^{-s})$ as $s\to\infty$, so that $M:=\int_0^\infty s\,|g(s)|\,\dd s<\infty$ and $\varepsilon(t):=t\,\sup_{s\ge t/2}|g(s)|\to0$ as $t\to\infty$. For $t>0$ and $\nu\in[\nu_0,1]$ we write
\begin{align*}
t^{1-\nu}\int_0^t(t-s)^{\nu-1}g(s)\,\dd s-\int_0^{t/2}g(s)\,\dd s
&=\int_0^{t/2}\Bigl[\Bigl(1-\frac st\Bigr)^{\nu-1}-1\Bigr]g(s)\,\dd s\\
&\qquad+\int_{t/2}^t\Bigl(1-\frac st\Bigr)^{\nu-1}g(s)\,\dd s .
\end{align*}
Since $0\le(1-y)^{\nu-1}-1\le(1-y)^{-1}-1\le2y$ for $0\le y\le\frac12$, the first integral on the right-hand side is at most $2M/t$ in absolute value. The absolute value of the second one is at most
\[
\sup_{s\ge t/2}|g(s)|\int_{t/2}^t\Bigl(1-\frac st\Bigr)^{\nu-1}\dd s=\sup_{s\ge t/2}|g(s)|\cdot\frac{t\,2^{-\nu}}{\nu}\le\frac{\varepsilon(t)}{\nu_0}.
\]
Finally, $\int_0^{t/2}g\to\int_0^\infty g$ as $t\to\infty$, and $\int_0^\infty g$ is equal to $-\lambda/12$ for $g=f_\lambda$, by \eqref{eq:intf}, and to $1$ for $g(s)=s\,e^{-s}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:negative}]
Recall that $\delta(0)=2$ and that $\delta(\lambda)<3$ for all $\lambda\le0$, by Theorem~\ref{thm:main}.

\emph{Step 1: a zero at the critical exponent.} Let $\lambda<0$ and $\nu^*:=\nu^*(\lambda)$. We claim that there is $t^*>0$ such that
\begin{equation}\label{eq:zero}
\mathcal I^\lambda_{\nu^*}(t^*)=0 .
\end{equation}
Let $s_1$ be as in Lemma~\ref{lem:frac}(ii). Since $-\lambda/12>0$, Lemma~\ref{lem:frac}(iii) with $\nu_0:=\nu^*/2$ yields a number $T_0>s_1$ such that $\mathcal I^\lambda_\nu(t)>0$ for all $t\ge T_0$ and all $\nu\in[\nu_0,1]$. Choose $\nu_k\in[\nu_0,\nu^*)$ with $\nu_k\to\nu^*$. By \eqref{eq:nustar}, for every $k$ there is $t_k>0$ such that $\mathcal I^\lambda_{\nu_k}(t_k)<0$, and necessarily $s_1<t_k<T_0$. Passing to a subsequence, we may assume that $t_k\to t^*\in[s_1,T_0]$. Then $\mathcal I^\lambda_{\nu^*}(t^*)\le0$ by Lemma~\ref{lem:frac}(i), whereas $\mathcal I^\lambda_{\nu^*}\ge0$ by \eqref{eq:nustar}. This proves \eqref{eq:zero}.

\emph{Step 2: $\delta$ is strictly decreasing.} Let $\lambda<\lambda'\le0$, and let $\nu^*=\nu^*(\lambda)$ and $t^*$ be as in Step~1. By \eqref{eq:Ilambda} and \eqref{eq:zero},
\[
\mathcal I^{\lambda'}_{\nu^*}(t^*)=-\frac{\lambda'-\lambda}{12}\,B_{\nu^*}(t^*)<0 .
\]
By \eqref{eq:nustar}, applied to $\lambda'$, this means that $\nu^*(\lambda)<\nu^*(\lambda')$, that is, $\delta(\lambda')<\delta(\lambda)$. In particular, $\delta(\lambda)>\delta(0)=2$ for every $\lambda<0$.

\emph{Step 3: $\delta$ is continuous from the left.} Let $\lambda_0\le0$. As $\delta$ is decreasing, the limit $L:=\lim_{\lambda\to\lambda_0^-}\delta(\lambda)$ exists, and $\delta(\lambda_0)\le L\le3$. Suppose that $\delta(\lambda_0)<L$, and choose $r$ with $\delta(\lambda_0)<r<L$. For every $\lambda<\lambda_0$ we have $r<\delta(\lambda)$, so that $x^rh_\lambda(x)$ is completely monotonic. Since
\[
x^rh_\lambda(x)-x^rh_{\lambda_0}(x)=\frac{\lambda_0-\lambda}{12}\cdot\frac{1}{x^{3-r}(x+1)^2}
\]
tends to $0$ together with all its derivatives as $\lambda\to\lambda_0$, the function $x^rh_{\lambda_0}(x)$ is completely monotonic as well. Hence $r\le\delta(\lambda_0)$, a contradiction.

\emph{Step 4: $\delta$ is continuous from the right.} Let $\lambda_0<0$ and $\nu^*:=\nu^*(\lambda_0)$; then $\nu^*<1$ by Step~2. Fix $\nu\in(\nu^*,1)$. By \eqref{eq:RL}, $I^\nu f_{\lambda_0}=I^{\nu-\nu^*}\bigl(I^{\nu^*}f_{\lambda_0}\bigr)$. The function $I^{\nu^*}f_{\lambda_0}$ is continuous, it is nonnegative by \eqref{eq:nustar}, and it is positive on an interval $(0,s_1]$ by Lemma~\ref{lem:frac}(ii), applied to $\lambda_0$. Therefore $\mathcal I^{\lambda_0}_\nu(t)>0$ for every $t>0$. Thus $\mathcal I^{\lambda_0}_\nu/B_\nu$ is a positive continuous function on $(0,\infty)$, and by Lemma~\ref{lem:frac}(ii),(iii) it has the positive limits $\frac{4-\lambda_0}{12}$ as $t\to0^+$ and $-\frac{\lambda_0}{12}$ as $t\to\infty$. Consequently, there is $c>0$ such that $\mathcal I^{\lambda_0}_\nu\ge c\,B_\nu$ on $(0,\infty)$. By \eqref{eq:Ilambda}, for $\lambda_0<\lambda\le\min\{0,\lambda_0+12c\}$,
\[
\mathcal I^{\lambda}_\nu=\mathcal I^{\lambda_0}_\nu-\frac{\lambda-\lambda_0}{12}\,B_\nu\ge\Bigl(c-\frac{\lambda-\lambda_0}{12}\Bigr)B_\nu\ge0,
\]
so that $\nu^*(\lambda)\le\nu$ by \eqref{eq:nustar}, that is, $\delta(\lambda)\ge3-\nu$. Since $\delta$ is decreasing and $\nu\in(\nu^*,1)$ was arbitrary, we conclude that $\lim_{\lambda\to\lambda_0^+}\delta(\lambda)\ge3-\nu^*=\delta(\lambda_0)$. The reverse inequality holds because $\delta$ is decreasing.

\emph{Step 5: the limit at $-\infty$.} Fix $\nu\in(0,1)$. By Lemma~\ref{lem:frac}(ii),(iii), applied with $\lambda=0$, the continuous function $\mathcal I^{0}_\nu/B_\nu$ on $(0,\infty)$ tends to $\frac13$ as $t\to0^+$ and to $0$ as $t\to\infty$. Hence there is $C\ge0$ such that $\mathcal I^{0}_\nu\ge-C\,B_\nu$ on $(0,\infty)$, and \eqref{eq:Ilambda} gives
\[
\mathcal I^{\lambda}_\nu=\mathcal I^{0}_\nu-\frac{\lambda}{12}\,B_\nu\ge\Bigl(-\frac{\lambda}{12}-C\Bigr)B_\nu\ge0\qquad\text{for all }\lambda\le-12C .
\]
By \eqref{eq:nustar}, $\delta(\lambda)\ge3-\nu$ for these $\lambda$. As $\nu\in(0,1)$ was arbitrary and $\delta<3$, we obtain $\delta(\lambda)\to3$ as $\lambda\to-\infty$.

\emph{Conclusion.} By Steps 2--5, $\delta$ is continuous and strictly decreasing on $(-\infty,0]$, with $\delta(0)=2$ and $\delta(\lambda)\to3$ as $\lambda\to-\infty$. By the intermediate value theorem, $\delta$ maps $(-\infty,0]$ onto $[2,3)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:all}]
By \eqref{eq:laplace} with $j=0$, \eqref{eq:phitaylor} and Watson's lemma, for every $\mu\in\R$,
\begin{equation}\label{eq:hinfty}
h_\mu(x)=\frac{4-\mu}{12}\,\frac1{x^{5}}+O\Bigl(\frac1{x^{6}}\Bigr)\qquad\text{as }x\to\infty .
\end{equation}

(a) If $r\le3$ and $\mu\ge4$, then $-x^rh_\mu(x)$ is completely monotonic by Theorem~\ref{thm:main}(c) and Lemma~\ref{lem:degree}(a). If $r>3$, then $-x^rh_\mu(x)$ is not completely monotonic by Proposition~\ref{prop:laurent}. If $\mu<4$, then $-x^rh_\mu(x)<0$ for all sufficiently large $x$ by \eqref{eq:hinfty}.

(b) If $r\ge3$, then $x^rh_\lambda(x)$ is not completely monotonic, by Proposition~\ref{prop:laurent} and Theorem~\ref{thm:main}(b). If $\lambda>0$, then $x^rh_\lambda(x)<0$ for all sufficiently small $x>0$ by \eqref{eq:laurent}. Now let $r<3$ and $\lambda\le0$. By Lemma~\ref{lem:degree}(a),(b), the function $x^rh_\lambda(x)$ is completely monotonic if and only if $r\le\delta(\lambda)$. For $r\le2$ this is always the case, and for $2<r<3$ it is equivalent to $\delta(\Lambda(r))\le\delta(\lambda)$, that is, to $\lambda\le\Lambda(r)$, because $\delta$ is strictly decreasing. The stated properties of $\Lambda$ follow from Theorem~\ref{thm:negative}.
\end{proof}

\begin{remark}\label{rem:Lambda}
The function $\Lambda$ of Corollary~\ref{cor:all} can be expressed in terms of $\varphi_0$ alone. Indeed, let $0<\nu\le1$ and $\lambda\le0$. By \eqref{eq:fraccrit} and \eqref{eq:Ilambda}, the function $x^{3-\nu}h_\lambda(x)$ is completely monotonic if and only if $\mathcal I^0_\nu-\frac{\lambda}{12}B_\nu\ge0$ on $(0,\infty)$, that is, if and only if $\lambda\le12\inf_{t>0}\mathcal I^0_\nu(t)/B_\nu(t)$. Comparing this with Corollary~\ref{cor:all}(b), we obtain
\[
\Lambda(r)=12\,\inf_{t>0}\frac{\int_0^t(t-s)^{2-r}\varphi_0'''(s)\,\dd s}{\int_0^t(t-s)^{2-r}s\,e^{-s}\,\dd s},\qquad 2\le r<3 .
\]
For $2<r<3$ the infimum is negative, whereas the quotient tends to $\frac13$ as $t\to0^+$ and to $0$ as $t\to\infty$, by Lemma~\ref{lem:frac}; hence the infimum is attained.
\end{remark}

\section{Numerical values and open questions}\label{sec:numerics}

By \eqref{eq:nustar}, we have $\delta(\lambda)=3-\nu^*(\lambda)$, where $\nu^*(\lambda)$ is the smallest $\nu\in(0,1]$ such that $I^\nu\varphi_\lambda'''\ge0$ on $(0,\infty)$. This makes it possible to compute $\delta(\lambda)$ numerically: we evaluated $\varphi_\lambda'''$ from the formulas of Sections~\ref{sec:density} and~\ref{sec:lemmas} (and from its Maclaurin expansion for small $t$), computed the fractional integrals by adaptive numerical quadrature, and determined $\nu^*(\lambda)$ by a standard root-finding method. The results are shown in Table~\ref{tab:delta}; they agree with the values obtained from the formula of Remark~\ref{rem:Lambda}. We emphasize that, in contrast to Theorems~\ref{thm:main} and~\ref{thm:negative}, these values are the result of floating point computations and are not rigorously certified.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccccc}
\toprule
$\lambda$ & $-0.01$ & $-0.05$ & $-0.1$ & $-0.25$ & $-0.5$ & $-1$ & $-2$ & $-4$ & $-8$ & $-16$\\
\midrule
$\delta(\lambda)$ & $2.048$ & $2.178$ & $2.296$ & $2.503$ & $2.658$ & $2.850$ & $2.937$ & $2.974$ & $2.990$ & $2.997$\\
\bottomrule
\end{tabular}
\caption{Numerical values of $\delta(\lambda)=\dcm^x[h_\lambda(x)]$, rounded to three decimal places.}\label{tab:delta}
\end{table}

By Step~1 of the proof of Theorem~\ref{thm:negative}, for $\lambda<0$ and $\nu=\nu^*(\lambda)$ the nonnegative function $I^\nu\varphi_\lambda'''$ has a zero in $(0,\infty)$. In our computations, the point $t^*(\lambda)$ at which this function attains its minimum value $0$ does not depend continuously on $\lambda$: for example, $t^*\approx10.2$ for $\lambda=-0.1$ but $t^*\approx3.9$ for $\lambda=-0.25$, and $t^*\approx3.3$ for $\lambda=-1$ but $t^*\approx8.6$ for $\lambda=-2$. This suggests that $\delta$ is not differentiable at the corresponding transition values of $\lambda$.

We conclude with some questions which are suggested by Theorem~\ref{thm:negative} and Table~\ref{tab:delta}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Is $\delta$ real-analytic on $(-\infty,0)$ outside a finite set of points? At how many points does $\delta$ fail to be differentiable?
\item What is the asymptotic behaviour of $3-\delta(\lambda)$ as $\lambda\to-\infty$, and of $\delta(\lambda)-2$ as $\lambda\to0^-$?
\item Is there a closed-form expression for $\delta(\lambda)$ for some $\lambda<0$, or for $\Lambda(r)$ for some $r\in(2,3)$ (compare Remark~\ref{rem:Lambda})?
\end{enumerate}

\subsection*{Note on the second version}
The first version of this note, posted on Hexagon in December 2026 as \texttt{hexagon:2612.00728v1}, presented the failure of Qi's conjecture as a new result. At that time the author was not aware of the earlier refutation by Salazar and Pudim~AI~\cite{Pudim}, which is now credited in the abstract and in the introduction; the references \cite{ATM} and \cite{Pudim} have been added. The statements and the proofs of Theorems~\ref{thm:main} and~\ref{thm:negative} and of Corollary~\ref{cor:all} are unchanged.

\subsection*{Computer verification}
The identities of Lemma~\ref{lem:Gid}, the formulas for the coefficients $g^{(j)}_n$ and the entries of Table~\ref{tab:g}, the expansion \eqref{eq:sigmataylor} and the formula $\tilde v_\lambda''=\sigma_\lambda$ in the proof of Proposition~\ref{prop:density} are elementary but somewhat tedious to check by hand. They were also verified with the computer algebra system SymPy. The corresponding Python script, which in addition tests the statements of Sections~\ref{sec:density}--\ref{sec:negative} numerically and recomputes Table~\ref{tab:delta}, accompanies this note as the ancillary file \texttt{anc/verify.py}.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from the AI system Claude (Anthropic), which was used for the literature search, for the numerical experiments that led to the results, and for help with the derivation and the drafting of the proofs and of the manuscript. The author has verified all statements and proofs and takes full responsibility for the content of this note.

\end{document}